\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Symmetric EF1 partitions: uniqueness and random instances}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{conjA}{Conjecture A}
\newtheorem*{conjB}{Conjecture B}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\file}[1]{\texttt{#1}}

\title[Symmetric EF1 partitions]{Symmetric EF1 partitions: uniqueness and random instances}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A partition of indivisible goods into $n$ bundles is symEF1 for $n$ agents with additive valuations if no agent, holding
any of the bundles, envies another bundle after its best good is taken out. Johnston and Kazachkov introduced this notion
in 2024. They conjectured that an instance with $m>n$ distinct goods that has a symEF1 partition has at least two of them,
and that for fixed $n$ a random instance has one with probability tending to $1$ as $m$ grows. We show that the first
conjecture is true for two agents and $m\ge4$ and false in all other cases: for all $n\ge3$ and $m>n$ there is an instance
with exactly one symEF1 partition. One example has three agents and six goods, and every agent wants three of them. The
proof for two agents works with the graph that Johnston and Kazachkov used to show that a symEF1 partition exists in this
case. We prove the second conjecture. If all values are independent and uniform on $\{0,1,\dots,M\}$ or on $[0,1]$, then
the probability that there is no symEF1 partition is at most $Ce^{-cm}$, where $C,c>0$ depend only on $n$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Symmetric EF1 partitions}

There are $n\ge2$ agents and $m$ goods. For agent $i$ the good $g$ has the value $v_i(g)\ge0$, and a set $A$ of goods has
the value $v_i(A)=\sum_{g\in A}v_i(g)$. We write
\[
  v_i^-(A)=v_i(A)-\max_{g\in A}v_i(g),\qquad v_i^-(\emptyset)=0,
\]
for the value that is left when the best good is taken out. A \emph{partition} divides the goods into $n$ bundles
$A_1,\dots,A_n$. Bundles may be empty, and their order does not matter. The partition is \emph{symEF1} (symmetrically
envy-free up to one good) if
\begin{equation}\label{eq:def}
  v_i(A_k)\ge v_i^-(A_l)\qquad\text{for all agents $i$ and all $k,l\in\{1,\dots,n\}$.}
\end{equation}
So whoever gets whichever bundle, the allocation is envy-free up to one good (EF1) in the usual sense \cite{LMMS,Budish}. The
notion was introduced by Johnston and Kazachkov \cite{JK}. It is the case of $n$ bundles and $c=1$ of the consensus division
up to $c$ goods that Manurangsi and Suksompong \cite{MS} defined for any number of bundles.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & $a$ & $b$ & $c$ & $d$ & $e$ & $f$\\
\midrule
agent 1 & 1 & 0 & 0 & 0 & 1 & 1\\
agent 2 & 0 & 1 & 0 & 1 & 0 & 1\\
agent 3 & 0 & 0 & 1 & 1 & 1 & 0\\
\bottomrule
\end{tabular}
\qquad\qquad
\begin{tikzpicture}[baseline=(current bounding box.center),scale=0.75]
  \coordinate (a) at (0,0);
  \coordinate (b) at (4,0);
  \coordinate (c) at (2,3.2);
  \coordinate (d) at (3,1.6);
  \coordinate (e) at (1,1.6);
  \coordinate (f) at (2,0);
  \fill[black!15] (a)--(f)--(e)--cycle;
  \fill[black!15] (b)--(d)--(f)--cycle;
  \fill[black!15] (c)--(e)--(d)--cycle;
  \draw (a)--(b)--(c)--cycle;
  \draw (d)--(e)--(f)--cycle;
  \node[circle,draw,fill=black,text=white,inner sep=0pt,minimum size=15pt] at (a) {$a$};
  \node[circle,draw,fill=black,text=white,inner sep=0pt,minimum size=15pt] at (d) {$d$};
  \node[circle,draw,fill=white,inner sep=0pt,minimum size=15pt] at (b) {$b$};
  \node[circle,draw,fill=white,inner sep=0pt,minimum size=15pt] at (e) {$e$};
  \node[rectangle,draw,fill=white,inner sep=0pt,minimum size=14pt] at (c) {$c$};
  \node[rectangle,draw,fill=white,inner sep=0pt,minimum size=14pt] at (f) {$f$};
\end{tikzpicture}
\medskip
\caption{Three agents and six goods with exactly one symEF1 partition. The corners of a shaded triangle are the three
goods that one of the agents wants.}
\label{tab:six}
\end{table}

Table~\ref{tab:six} shows an example with values $0$ and $1$. We say that an agent \emph{wants} the goods of value $1$. The
partition $\{a,d\}$, $\{b,e\}$, $\{c,f\}$ is symEF1, because every bundle has the value $1$ for every agent. There is no other
one. If a bundle contained two of the three goods that an agent wants, then some other bundle would contain none of them, and
this violates~\eqref{eq:def}, since $0<1$. So the three goods that an agent wants are in three different bundles. Hence $d$, $e$
and $f$ are in different bundles: agent 3 separates $d$ from $e$, agent 2 separates $d$ from $f$, and agent 1 separates $e$ from
$f$. Agent 1 also separates $a$ from $e$ and $f$, so $a$ is in the bundle of $d$. In the same way $b$ is in the bundle of $e$,
and $c$ is in the bundle of $f$.

\subsection{Two conjectures}

Following \cite{JK} we call the goods of an instance \emph{distinct} if every good has a positive value for at least one agent
and no two goods have the same values for all agents. Johnston and Kazachkov, who say item for good, stated the following
conjectures.

\begin{conjA}[{\cite[Conjecture 22]{JK}}]
If there exists a symEF1 allocation for $n$ agents and $m>n$ distinct items, then there are at least two distinct symEF1
allocations.
\end{conjA}

\begin{conjB}[{\cite[Conjecture 23]{JK}}]
For any fixed number of agents $n$, as the number of items $m$ grows to infinity, the probability that an instance has a
symEF1 allocation goes to $1$.
\end{conjB}

Allocations are distinct if the partitions are different. Conjecture~B is based on simulations with three to five agents and up
to fifteen goods, in which all values are independent and uniform on $\{0,1,\dots,M\}$ \cite[Section 6]{JK}.

The following was known. For two agents there is always a symEF1 partition \cite[Corollary 13]{JK}, but for $n\ge3$ agents and
$n+1$ goods there need not be one \cite[Example 6]{JK}. For two agents and four distinct goods there are at least two
\cite[Proposition 17]{JK}, and for two agents and three goods there can be exactly one \cite[Example 16]{JK}. So the condition
$m>n$ in Conjecture~A cannot be meant literally for $n=2$. Table~\ref{tab:six} shows that this is not the only exception.

\subsection{Results}

\begin{theorem}\label{thm:one}
Let $m>n\ge2$.
\begin{enumerate}
\item[(a)] If $n=2$ and $m\ge4$, then every instance with $n$ agents and $m$ goods has at least two symEF1 partitions.
\item[(b)] In all other cases, that is, for $n=2$, $m=3$ and for $n\ge3$, there is an instance with $n$ agents and $m$ distinct
goods that has exactly one symEF1 partition.
\end{enumerate}
\end{theorem}

So Conjecture~A is true for two agents and at least four goods, and false in all other cases.

\begin{theorem}\label{thm:random}
For every $n\ge2$ there are constants $C,c>0$ with the following property. Let $m\ge1$, and let the $nm$ values $v_i(g)$ be
independent and all of them uniform on $\{0,1,\dots,M\}$ for some $M\ge1$, or all of them uniform on $[0,1]$. Then the
probability that there is no symEF1 partition is at most $Ce^{-cm}$.
\end{theorem}

So Conjecture~B is true. This is not surprising: for two bundles and random vectors with a continuous distribution in a fixed
dimension much more is known about the best possible balance, see \cite{Costello,TMR}.

We often use that $v_i^-(A)\le v_i(A)-v_i(g)$ for every $g\in A$, and that $v_i^-(A)\le v_i^-(B)$ if $A\subseteq B$.

\section{Instances with exactly one symEF1 partition}\label{sec:unique}

\subsection{Values zero and one}

If all values are $0$ or $1$, we describe a good by the set of the agents who want it. In Table~\ref{tab:six} these sets are
$\{1\}$, $\{2\}$, $\{3\}$, $\{2,3\}$, $\{1,3\}$ and $\{1,2\}$.

\begin{lemma}\label{lem:want}
Let all values be $0$ or $1$, and let agent $i$ want at least $n$ goods. Then every bundle of a symEF1 partition contains a good
that agent $i$ wants. If agent $i$ wants exactly $n$ goods, then every bundle contains exactly one of them.
\end{lemma}

\begin{proof}
If a bundle $A$ contained no such good, then one of the other $n-1$ bundles, $B$, would contain two of them, and
$v_i(A)=0<1\le v_i^-(B)$. The second statement follows from the first.
\end{proof}

\begin{proposition}\label{prop:zeroone}
Let $n\ge3$ and $1\le r\le n$, or let $n=2$ and $r=1$. Put $k=\min(r+1,n)$, and choose $r$ pairs of complementary nonempty subsets
of $\{1,\dots,k\}$. The instance with $n$ agents and the $n+r$ goods
\begin{enumerate}
\item[(i)] the $2r$ sets in the chosen pairs,
\item[(ii)] if $r<n$, the $n-r$ sets $\{1,\dots,l\}$ with $k\le l\le n$
\end{enumerate}
has exactly one symEF1 partition. Its bundles are the $r$ pairs and the single goods in \textup{(ii)}.
\end{proposition}

\begin{proof}
There are $2^{k-1}-1$ pairs of complementary nonempty subsets of $\{1,\dots,k\}$, and this number is at least $r$ in all cases.
Each agent $i\le k$ wants one good of each pair and all goods in (ii), exactly $n$ goods. By Lemma~\ref{lem:want} every bundle of a
symEF1 partition contains exactly one good that agent $i$ wants, for every $i\le k$. All these agents want the goods in (ii), and
every good is wanted by at least one of them. So each good in (ii) is alone in its bundle. The other $r$ bundles contain the $2r$
goods in (i). None of these goods is wanted by all agents $i\le k$, so each of the $r$ bundles contains at least two of them. Hence it
contains exactly two, and these are complementary.

Conversely, in this partition no agent wants two goods of the same bundle. So $v_i^-(A)=0$ for all bundles $A$, and
\eqref{eq:def} holds.
\end{proof}

For $n=r=3$ this is Table~\ref{tab:six}. For $r=1$ the goods are $\{1\}$, $\{2\}$ and all $\{1,\dots,l\}$ with $2\le l\le n$.

\subsection{Small goods}

For more than $2n$ goods we add goods of very small value. To \emph{add $t$ small goods} to an instance with integer values means to
add goods $s_1,\dots,s_t$ with $v_i(s_j)=2^{-j}$ for all agents $i$. Let $w(X)$ be the value of a set $X$ of small goods. Then
$w(X)<1$, and $s_j$ is worth more than all small goods with larger index together.

\begin{lemma}\label{lem:small}
Let an instance have integer values, and add small goods. If $A_1\cup X_1,\dots,A_n\cup X_n$ is a symEF1 partition of the new
instance, where the sets $X_k$ contain the small goods, then $A_1,\dots,A_n$ is a symEF1 partition of the old instance.
\end{lemma}

\begin{proof}
We have $v_i(A_k)+1>v_i(A_k\cup X_k)\ge v_i^-(A_l\cup X_l)\ge v_i^-(A_l)$, and $v_i(A_k)$ and $v_i^-(A_l)$ are integers.
\end{proof}

\begin{lemma}\label{lem:place}
Let an instance with integer values have exactly one symEF1 partition $A_1,\dots,A_n$. Suppose that
\begin{enumerate}
\item[(i)] $v_i(A_k)\ge1$ for all $i$ and $k$, and $v_i(A_k)>v_i^-(A_1)$ for all $i$ and all $k\ge2$,
\item[(ii)] for every $l\ge2$ there are an agent $i$ and a $k\notin\{1,l\}$ with $v_i(A_k)=v_i^-(A_l)$.
\end{enumerate}
Then the instance with $t\ge0$ small goods added has exactly one symEF1 partition, too: all small goods join the bundle $A_1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:small} the bundles of a symEF1 partition of the new instance are $A_1\cup X_1,\dots,A_n\cup X_n$ with sets $X_k$
of small goods. Suppose that $X_1$ does not contain all small goods. Let $s_j$ be the first one that is not in $X_1$, let
$s_j\in X_l$, and choose $i$ and $k$ as in (ii). All goods in $X_k$ have a larger index than $j$, so $w(X_k)<w(X_l)$. By (i) the best
good in $A_l\cup X_l$ for agent $i$ is in $A_l$. Hence
\[
  v_i^-(A_l\cup X_l)=v_i^-(A_l)+w(X_l)>v_i(A_k)+w(X_k)=v_i(A_k\cup X_k),
\]
a contradiction. Conversely, let all small goods join $A_1$. This is symEF1, because the value of $A_1$ grows, and
$v_i^-(A_1\cup X_1)=v_i^-(A_1)+w(X_1)<v_i^-(A_1)+1\le v_i(A_k)$ for $k\ge2$ by (i).
\end{proof}

\begin{proposition}\label{prop:four}
Let $n\ge4$. Take the $2n-1$ goods $g=\{1,\dots,n\}$, $p_j=\{1,j\}$ for $2\le j\le n$, $q_2=\{2,\dots,n\}$, and
$q_j=\{1,\dots,n\}\setminus\{j\}$ for $3\le j\le n$. This instance has exactly one symEF1 partition, $A_1=\{g\}$ and
$A_j=\{p_j,q_j\}$ for $2\le j\le n$, and it satisfies the conditions of Lemma~\ref{lem:place}.
\end{proposition}

\begin{proof}
Agent $1$ wants all goods except $q_2$, which are $2n-2\ge n$ goods. Agent $2$ wants $g$, $p_2$ and all $q_j$, which are $n+1$ goods.
Agent $j\ge3$ wants $g$, $p_j$ and all $q_k$ with $k\ne j$, which are $n$ goods. So by Lemma~\ref{lem:want} the union of the goods in
every bundle of a symEF1 partition is $\{1,\dots,n\}$. All goods except $g$ are proper subsets of $\{1,\dots,n\}$, so each of the $n-1$
bundles without $g$ contains at least two of these $2n-2$ goods. Hence it contains exactly two, and $g$ is alone. The union of $p_j$ and
$p_k$ has at most three elements, and $n\ge4$. So each of these $n-1$ bundles contains exactly one of the $n-1$ goods $p_j$ and one good
$q_k$. The latter must contain all agents except possibly $1$ and $j$. For $j=2$ this leaves only $q_2$. For $j\ge3$ it leaves $q_2$ and
$q_j$, but $q_2$ is already used.

Conversely, in the partition $A_1,\dots,A_n$ agent $1$ wants both goods of $A_3,\dots,A_n$ and one good of $A_1$ and of $A_2$. Agent $2$
wants both goods of $A_2$ and one good of every other bundle. All other agents want exactly one good of every bundle. So
$v_i(A_k)\ge1\ge v_i^-(A_l)$ for all $i,k,l$. Condition (i) holds because $v_i^-(A_1)=0$. Condition (ii) holds because
$v_1(A_2)=1=v_1^-(A_l)$ for $l\ge3$ and $v_2(A_3)=1=v_2^-(A_2)$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lc@{\qquad}cc@{\qquad}ccc@{}}
\toprule
 & $g$ & $b_1$ & $b_2$ & $c_1$ & $c_2$ & $c_3$\\
\midrule
agent 1 & 4 & 4 & 4 & 1 & 1 & 2\\
agent 2 & 4 & 0 & 4 & 3 & 2 & 2\\
agent 3 & 4 & 4 & 0 & 3 & 2 & 2\\
\bottomrule
\end{tabular}
\medskip
\caption{An instance with three agents to which small goods can be added.}
\label{tab:three}
\end{table}

\begin{proposition}\label{prop:three}
The instance in Table~\ref{tab:three} has exactly one symEF1 partition, $A_1=\{g\}$, $A_2=\{b_1,b_2\}$, $A_3=\{c_1,c_2,c_3\}$, and it
satisfies the conditions of Lemma~\ref{lem:place}.
\end{proposition}

\begin{proof}
Let a symEF1 partition consist of $\{g\}\cup X$, $U$ and $U'$ with $g\notin X$. Since $g$ is a best good for every agent,
\begin{equation}\label{eq:X}
  v_i(U)\ge v_i(X)\quad\text{and}\quad v_i(U')\ge v_i(X)\qquad\text{for }i=1,2,3.
\end{equation}

Suppose first that $b_1$ and $b_2$ are in the same bundle. If they are in $X$, then $v_1(X)\ge8$, but $v_1(U\cup U')\le4$. This
contradicts \eqref{eq:X}. So they are in $U$, say, and $v_1(U')\ge v_1^-(U)\ge4$. As $U'$ contains only goods $c_j$, it contains all
three of them, and we get the partition in the proposition.

Suppose next that one good $b_j$ is in $X$ and the other one, $b$, is not. Then $v_1(X)\ge4$, so $U$ and $U'$ are worth at least $4$ to
agent $1$. Since $b$, $c_1$, $c_2$, $c_3$ are worth $8$ together, $U$ and $U'$ are $\{b\}$ and $\{c_1,c_2,c_3\}$, and $X=\{b_j\}$. But one of the
agents $2$ and $3$ values $b$ at $0$ and $b_j$ at $4$. This contradicts \eqref{eq:X}.

Suppose finally that $U=\{b_1\}\cup Y$ and $U'=\{b_2\}\cup Y'$ with $X\cup Y\cup Y'=\{c_1,c_2,c_3\}$. For sets of goods $c_j$ the valuations
$v_2$ and $v_3$ are the same, say $v$. For agent $2$ we have $v_2(U)=v(Y)$ and $v_2^-(U')=v(Y')$, so $v(Y)\ge v(Y')$. In the same way agent
$3$ gives $v(Y')\ge v(Y)$. By \eqref{eq:X} we have $v(Y)=v(Y')\ge v(X)$. The three numbers have the sum $7$, so they are $3,3,1$. But no set of
goods $c_j$ has the value $1$.

The values of $A_1,A_2,A_3$ are $4,8,4$ for agent $1$ and $4,4,7$ for agents $2$ and $3$. Without the best good they are $0,4,2$ and
$0,0,4$. So the partition is symEF1 and satisfies (i). Condition (ii) holds because $v_1(A_3)=4=v_1^-(A_2)$ and $v_2(A_2)=4=v_2^-(A_3)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}(b)]
For $n=2$, $m=3$ and for $n\ge3$, $m\le2n$ use Proposition~\ref{prop:zeroone} with $r=m-n$. For $n=3$, $m\ge7$ add $m-6$ small goods to
Table~\ref{tab:three}, and for $n\ge4$, $m>2n$ add $m-2n+1$ small goods to the instance in Proposition~\ref{prop:four}. By
Lemma~\ref{lem:place} there is exactly one symEF1 partition. In all cases the goods are distinct.
\end{proof}

\begin{remark}\label{rem:zeros}
Zeros and ties are not essential. Let an instance have exactly one symEF1 partition, with nonempty bundles $A_1,\dots,A_n$. For a small
$\varepsilon>0$ and for every $k$ add $\varepsilon/|A_k|$ to the values of all goods in $A_k$ for all agents. Then $v_i(A_k)$ grows by
$\varepsilon$, and $v_i^-(A_l)$ grows by $\varepsilon-\varepsilon/|A_l|$. So all inequalities \eqref{eq:def} for this partition become strict. Every other partition
violates one of them, and still does if $\varepsilon$ is small enough. Therefore all instances in a neighborhood of the new one have exactly
one symEF1 partition. In particular, for all $m>n\ge3$ this happens with positive probability if the values are independent and uniform on
$[0,1]$.
\end{remark}

\begin{remark}\label{rem:family}
For $m=n+1$ there is a simple family with positive values. Let the values of every agent be positive and pairwise different. Let $x$ be the
least valuable good for agent $1$, and let all other agents have the same least valuable good $y\ne x$. Then $\{x,y\}$ and $n-1$ single goods
form the only symEF1 partition. Indeed, if a bundle were empty, then all others would contain at most one good. So there are a bundle $\{p,q\}$
and $n-1$ single goods $s$, and \eqref{eq:def} says that $v_i(s)\ge\min(v_i(p),v_i(q))$ for all $i$ and $s$. This holds if and only if the least
valuable good of every agent is $p$ or $q$. For $n=2$ this is \cite[Example 16]{JK}.
\end{remark}

\begin{remark}\label{rem:none}
Let $n\ge3$, and let agent $i$ want all of $n+1$ goods except the $i$th one. This instance has no symEF1 partition \cite[Example 6]{JK}.
By Lemma~\ref{lem:small} the same is true if small goods are added. So for all $m>n\ge3$ there are also instances without a symEF1
partition.
\end{remark}

\section{Two agents}\label{sec:two}

Let the number of goods be even, $2h$. For an agent with valuation $v$ we list the goods as $x_1,\dots,x_{2h}$ with $v(x_1)\ge\dots\ge
v(x_{2h})$ and call $P_k=\{x_{2k-1},x_{2k}\}$, $1\le k\le h$, the \emph{pairs} of this agent. A partition $\{A,B\}$ \emph{splits} a pair if
one of its goods is in $A$ and the other one in $B$. It is \emph{fair} for the agent if $v(A)\ge v^-(B)$ and $v(B)\ge v^-(A)$. Part (a) of
the following lemma is the case of two agents of \cite[Corollary 10]{JK}.

\begin{lemma}\label{lem:pairs}
Let $\{A,B\}$ be a partition of the $2h$ goods.
\begin{enumerate}
\item[(a)] If all pairs of the agent are split, then the partition is fair for the agent.
\item[(b)] Let $P_1\subseteq A$ and $P_i\subseteq B$ with $i\ge2$, let all other pairs be split, and put
\[
  \Delta=\sum_{k\ne1,i}\bigl(v(A\cap P_k)-v(B\cap P_k)\bigr).
\]
If the partition is not fair for the agent, then $v(x_2)+\Delta>v(P_i)$.
\item[(c)] Let $P_i\subseteq B$ with $i\ge2$, let all other pairs be split, and define $\Delta$ in the same way. If
$v(x_2)+\Delta\ge v(P_i)$, then the partition is fair for the agent.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the following remark. (*) If for every $k\le h$ the set $P_1\cup\dots\cup P_k$ contains at most $k$ goods of $U$ and at least $k$
goods of $W$, then $v^-(U)\le v(W)$. To see this, order the goods of $U$ and of $W$ as in the list $x_1,x_2,\dots$. For $1\le k<|U|$ the
$k$th good of $W$ is in $P_1\cup\dots\cup P_k$, and the $(k+1)$st good of $U$ is not. So the latter is worth at most as much as the former.
Now sum over $k$.

In (a) we can apply (*) to $U=B$, $W=A$ and to $U=A$, $W=B$. In (b) we can apply it to $U=B$, $W=A$, so $v(A)\ge v^-(B)$. If the
partition is not fair, then
\[
  v(P_i)+\sum_{k\ne1,i}v(B\cap P_k)=v(B)<v^-(A)=v(x_2)+\sum_{k\ne1,i}v(A\cap P_k).
\]
In (c) we can apply (*) to $U=A$, $W=B$, so $v(B)\ge v^-(A)$. If we take the good of $P_1$ out of $B$ instead of the best one, we see that
$v^-(B)\le v(P_i)+\sum_{k\ne1,i}v(B\cap P_k)$. The good of $P_1$ in $A$ is worth at least $v(x_2)$. Hence
$v(A)-v^-(B)\ge v(x_2)+\Delta-v(P_i)\ge0$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
  \foreach \k in {0,...,7} \coordinate (u\k) at ({112.5-45*\k}:1.4);
  \draw[very thick] (u0)--(u1) (u2)--(u3) (u4)--(u5) (u6)--(u7);
  \draw[dashed] (u1)--(u2) (u3)--(u4) (u5)--(u6) (u7)--(u0);
  \foreach \k in {0,2,4,5,7} \node[circle,draw,fill=black,inner sep=0pt,minimum size=6pt] at (u\k) {};
  \foreach \k in {1,3,6} \node[circle,draw,fill=white,inner sep=0pt,minimum size=6pt] at (u\k) {};
  \node at (90:1.6) {$P_1$};
  \node at (-90:1.62) {$P_i$};
  \node at (137:1.66) {$Q_j$};
  \node at (-43:1.66) {$Q_1$};
  \node at (112.5:1.74) {$a$};
  \node at (-67.5:1.74) {$c$};
\end{tikzpicture}
\caption{The partition $\{A,B\}$ in the proof of Theorem~\ref{thm:one}(a), for eight goods. Thick edges are the pairs of agent 1, dashed edges
the pairs of agent 2. Black goods are in $B$, white goods in $A$.}
\label{fig:cycle}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:one}(a)]
Let $m\ge4$. If $m$ is odd, add a good $o$ that is worth $0$ to both agents, and let it be the last one in both lists. A partition is symEF1
if and only if it is symEF1 without $o$. Now the number of goods is $2h$ with $h\ge2$, and $h\ge3$ if $m$ is odd. Let $P_1,\dots,P_h$ be the
pairs of agent $1$ and $Q_1,\dots,Q_h$ the pairs of agent $2$. Let $G$ be the graph with the goods as vertices and these $2h$ pairs as edges.
Every good is in one pair of each agent. So $G$ consists of disjoint cycles in which pairs of agent $1$ and of agent $2$ alternate. (Two
goods that form a pair of both agents are a cycle of length $2$.) All cycles have even length, so there is a partition $\{A^*,B^*\}$ that
splits all pairs. It is symEF1 by Lemma~\ref{lem:pairs}(a). This is the proof of existence in \cite{JK}. We need a second symEF1 partition,
and if $m$ is odd, it has to differ from $\{A^*,B^*\}$ by more than the place of $o$.

If $G$ has more than one cycle, choose a cycle that does not contain $o$, and exchange $A^*$ and $B^*$ on it. The new partition splits all pairs
as well. It is different from $\{A^*,B^*\}$, also without $o$, because there are goods other than $o$ on this cycle and outside of it.

Now let $G$ be a single cycle. Its length is $2h\ge4$, so every edge has two different neighbors. Hence there are $i,j\ge2$ such that $P_i$ is a
neighbor of $Q_1$ and $Q_j$ is a neighbor of $P_1$. If $m$ is odd, we choose them such that $i=j=h$ does not hold. This is possible: if $P_1$ and
$Q_1$ are not neighbors, there are two choices for $i$ and two for $j$. If they are neighbors, then $Q_j,P_1,Q_1,P_i$ are consecutive edges of a
cycle of length at least $6$, so $Q_j$ and $P_i$ are disjoint, whereas $o\in P_h\cap Q_h$.

If we remove the edges $P_i$ and $Q_j$, the cycle falls apart into two paths. Exchange $A^*$ and $B^*$ on one of them. The new partition splits all
pairs except $P_i$ and $Q_j$. Since it splits the other $h-1$ pairs of agent $1$, the bundle that contains $P_i$ has $h+1$ goods. The same is
true for the bundle that contains $Q_j$, so these are the same bundle. We call it $B$, and the other one $A$, see Figure~\ref{fig:cycle}.

Let $a$ be the common good of $Q_j$ and $P_1$, and let $c$ be the common good of $P_i$ and $Q_1$. Both are in $B$. We move $a$ from $B$ to $A$ and
call the result $\{A_1,B_1\}$. If we move $c$ instead, we get $\{A_2,B_2\}$. The partition $\{A_1,B_1\}$ splits all pairs of agent $2$, so it is
fair for agent $2$. Moreover $P_1\subseteq A_1$ and $P_i\subseteq B_1$, and the other pairs of agent $1$ are split as before. If $\{A_1,B_1\}$ is
fair for agent $1$ as well, it is symEF1. If not, then $\{A,B\}$ is fair for agent $1$ by Lemma~\ref{lem:pairs}(b) and (c), since $\Delta$ is the
same for both partitions. With the roles of the agents exchanged we see that $\{A_2,B_2\}$ is symEF1 or $\{A,B\}$ is fair for agent $2$. So one
of the three partitions $\{A,B\}$, $\{A_1,B_1\}$, $\{A_2,B_2\}$ is symEF1.

None of them splits all pairs, so they are different from $\{A^*,B^*\}$. Let $m$ be odd. If one of them arose from $\{A^*,B^*\}$ by moving only
$o$, then the pairs that it does not split would be $P_h$ and $Q_h$. But $\{A_1,B_1\}$ does not split two pairs of agent $1$, $\{A_2,B_2\}$ does not
split two pairs of agent $2$, and for $\{A,B\}$ we have excluded $i=j=h$.
\end{proof}

\section{Random instances}\label{sec:random}

The first step is a standard rounding argument from discrepancy theory.

\begin{lemma}\label{lem:round}
Every finite family of vectors in $[0,1]^n$ can be divided into $n$ classes such that in every coordinate the sums of any two classes
differ by at most $2n^2$.
\end{lemma}

\begin{proof}
Let $u_1,\dots,u_N$ be the vectors and $S$ their sum. Consider all real numbers $x_{jk}\ge0$, $1\le j\le N$, $1\le k\le n$, with
$\sum_kx_{jk}=1$ for all $j$ and $\sum_jx_{jk}u_j=\frac1nS$ for all $k$. They form a bounded polyhedron, which contains the point with all
$x_{jk}=\frac1n$. So it has a vertex. At a vertex the number of nonzero $x_{jk}$ is at most the number $N+n^2$ of equations. Every $j$ has at least
one nonzero $x_{jk}$, so at most $n^2$ indices $j$ have more than one. For every other $j$ there is a $k$ with $x_{jk}=1$, and we put $u_j$ into class $k$. We
put the at most $n^2$ remaining vectors into arbitrary classes. Then the sum of every class differs from $\sum_jx_{jk}u_j=\frac1nS$ by at most $n^2$
in every coordinate.
\end{proof}

\begin{proposition}\label{prop:box}
Let all values be in $[0,1]$. Let $0<\sigma\le1$ and $0\le\delta<\sigma/2$, and let $K\ge n(2n^2+1)/\sigma$ be an integer. Suppose that at least $n$ goods
are worth at least $\sigma+2nK\delta$ to every agent, and that for every agent $i$ at least $K$ goods are worth between $\sigma-\delta$ and
$\sigma+\delta$ to agent $i$ and at most $\delta$ to every other agent. Then there is a symEF1 partition.
\end{proposition}

\begin{proof}
Choose $n$ goods of the first kind, and choose $K$ goods of the second kind for every agent $i$. No good is chosen twice, because
$\delta<\sigma-\delta$. Put one of the $n$ goods into each bundle, and distribute all goods that are not chosen by Lemma~\ref{lem:round}. For every
agent the values of two bundles now differ by at most $2n^2+1$.

Now add the $nK$ goods of the second kind. For the moment we count those that belong to agent $i$ as worth exactly $\sigma$ to agent $i$ and $0$ to
all others. Add the $K$ goods that belong to agent $i$ one after the other, always to a bundle that has the least value for agent $i$ at that time.
If the largest and the least value for agent $i$ differ by at most $\sigma$, then this remains so. As long as they differ by more, the largest value
does not change, and the sum of the differences to it, which is at most $n(2n^2+1)$ in the beginning, drops by $\sigma$ in every step. So after at
most $K$ steps the largest and the least value differ by at most $\sigma$.

Each of the $nK$ goods was counted with an error of at most $\delta$. So the true values of two bundles differ by at most $\sigma+2nK\delta$ for every
agent, and every bundle contains a good that is worth at least as much. This gives \eqref{eq:def}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:random}]
If a random variable $N$ is binomial with $m$ trials and a success probability of at least $p>0$, then for every fixed $K$ the probability of $N<K$ is
at most $Ce^{-cm}$, with constants $C,c>0$ that depend only on $K$ and $p$. So we only have to find $\sigma$, $\delta$ and $K$ such that a given good is of
the first kind in Proposition~\ref{prop:box} with probability at least $p>0$, and for every agent $i$ of the second kind with probability at least $p$.

Let the values be uniform on $\{0,1,\dots,M\}$. We divide them by $M$, which does not matter for \eqref{eq:def}. With $\sigma=1/M$, $\delta=0$ and
$K=nM(2n^2+1)$ we can take $p=(M+1)^{-n}$. This proves the bound with constants that depend on $n$ and $M$, and with it Conjecture~B.

To get constants that do not depend on $M$, let $\sigma=\frac14$, $K=4n(2n^2+1)$ and $\delta=1/(8nK)$. Then $\sigma+2nK\delta=\frac12$. For values that are
uniform on $[0,1]$ we can take $p=\delta^n$. Let the values be uniform on $\{0,1,\dots,M\}$ with $M\ge2/\delta$, and divide them by $M$ again. An interval of
length at least $\delta$ in $[0,1]$ contains at least $\delta M-1\ge\delta M/2$ multiples of $1/M$. So a value lies in it with probability at least
$\delta M/(2M+2)\ge\delta/4$, and we can take $p=(\delta/4)^n$. For the finitely many $M<2/\delta$ we use the first case.
\end{proof}

\section{Programs and open questions}\label{sec:end}

Two Python programs accompany this paper as ancillary files. They need no other packages, share no code, use exact arithmetic, and run for less
than a minute each. The program \file{verify.py} goes through all partitions that can satisfy \eqref{eq:def}. It confirms both tables and the
instances for Theorem~\ref{thm:one}(b) with three to six agents and at most $13$ goods. It also follows the proof of Theorem~\ref{thm:one}(a) in
$26341$ instances with $4$ to $25$ goods and the proof of Proposition~\ref{prop:box} in small cases, and tests the resulting partitions with the
definition. The program \file{second\_check.py} confirms Theorem~\ref{thm:one}(b) in another way for three to five agents and at most $11$ goods, up
to $10$ goods also after a change as in Remark~\ref{rem:zeros}. It finds at least two symEF1 partitions in $7634$ instances with two agents and $4$ to
$9$ goods, and it tests Lemmas~\ref{lem:pairs} and~\ref{lem:round} and Proposition~\ref{prop:box} with random numbers. No computation is used in the
proofs.

Three questions remain open. (1) How many symEF1 partitions do two agents have at least? For distinct goods with values in $\{0,1,2,3\}$ the least
numbers are $2,3,5$ for $m=4,5,6$. The number of EF1 allocations for two agents grows exponentially with $m$ \cite{Suk}. Is this also true for symEF1
partitions? (2) How many goods are needed, as a function of $n$, so that the probability in Theorem~\ref{thm:random} tends to $0$ as $n$ grows?
(3) Johnston and Kazachkov also conjectured that there is always a partition that satisfies \eqref{eq:def} if up to $n-1$ goods, instead of one, may be
taken out of $A_l$ \cite[Conjecture 24]{JK}. For $n=2$ this is their existence theorem. For all sufficiently large $n$ it follows from a theorem of
Manurangsi and Suksompong, by which $O(\sqrt n)$ goods are enough \cite[Theorem 1.3]{MS}. This order is the right one \cite{MM}. For small $n\ge3$ the
question is open.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}